\pdftrailerid{}

\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A divergent fourth cumulant in Gaussian chains with irrational soft momenta},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}\newcommand{\dd}{\,\mathrm d}
\newcommand{\cum}{\operatorname{cum}}
\newcommand{\avg}[1]{\left\langle #1\right\rangle_0}
\newcommand{\dk}{\frac{\dd k}{2\pi}}
\title{A divergent fourth cumulant in Gaussian chains\\with irrational soft momenta}\author{Mark Gladden - Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The fourth derivative at zero of a normalized log moment-generating function can diverge even when the elementary cosine has a summable time correlation. We prove this for scalar Gaussian chains with finitely many simple pairs of soft momenta, at least one irrational in units of a full turn, when the elementary temporal decay exponent exceeds three. We first take the massless bulk vertex state, then the spatial limit at fixed sampled time length, and finally enlarge the time window. Four elementary insertions can be neutral only by pairing opposite charges at each occupied site. Every two-site connected term is nonnegative, while the one-site cumulant is absolutely summable over relative times. For any exponent strictly between zero and one, the fourth derivative grows at least as fast as a positive constant times that power of the time length for sufficiently long windows. For a modulated rotor reference we determine the dyadic residual-charge module, distinguish it from a complete cyclotomic lattice, and compare the core costs of patterns with identical charge. The divergence rules out uniformly bounded holomorphic pressures on a common neighborhood of zero. It does not determine the phase or a mass gap of the compact rotor.
\end{abstract}

\section{What a single cosine misses}
Imagine measuring the temporal correlation of an elementary vortex at one lattice site. At a stiffness for which it falls as roughly the sixteenth power of inverse time, one would scarcely expect a large fourth-order response to the same local source. Yet in the chain with dispersion $|4\cos k-1|$, the difference of vertices nineteen sites apart has a temporal-pair exponent of about $0.127$ at this very stiffness. The two insertions nearly cancel at the soft momentum. Their partners at a later time make the four-insertion configuration \emph{exactly} neutral. Its prefactor is tiny, but the sum over the time separation diverges. The question is whether the other connected configurations can cancel this effect.

We answer that question for the fourth derivative of a specified Gaussian pressure. Our starting model, its modulated conserved charges, integer heights and proposed two-mode liquid are due to Sala, You, Hauschild and Motrunich \cite[Secs.~VI--VII, Eq.~(F21), and App.~G.1]{sala}. Incommensurate generation of small charges and long crossover scales already occur in the impurity problem of Friedman et al.~\cite{friedman}. Composite-operator tests for stability also occur in sliding phases \cite{ohern} and the exciton Bose liquid \cite{lake}. The Gaussian symbol in Eq.~(F21) of \cite{sala} and the elementary two-vertex correlators in its App.~G.1 are inputs to our comparison, not our conclusions. The result here concerns the \emph{full} fourth coefficient of a bulk source for finitely many isolated modes. Its proof relies on a sign valid at any four times, not on a renormalization flow imported from an impurity.

Figure~\ref{fig:slopes} shows the effect in the motivating example: only selected separations give a small exponent.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/dipole-slopes.pdf}
\caption{Recurrence dipoles in the Gaussian reference $D(k)=4\cos k-1$ at $\kappa=0.2$.
Each point is the exact formula $A_r=4A\sin^2(rk_*/2)$, with $\cos k_*=1/4$; the three diamonds mark separations used in the numerical checks. The elementary pattern has slope $A$. In the shaded region a rectangle tail $T^{-A_r}$ has a divergent time sum.}\label{fig:slopes}
\end{figure}

Section~\ref{sec:model} defines the state and fixes the limit order. The proof in Section~\ref{sec:proof} uses the geometry of four unit charges to separate the two-site contribution from the one-site correction. Section~\ref{sec:rotor} gives an exact occupation-to-height sector check and a leading Gaussian-shell calculation for the motivating rotor. Section~\ref{sec:arith} identifies the complete charge module and shows why omitting a conjugate node can reverse an arithmetic stability test. Section~\ref{sec:cost} compares core costs and numerical checks. None of these steps passes from the Gaussian derivative to an interacting phase diagram.

\section{The massless vertex state and its pressure}\label{sec:model}
Let $D$ be a smooth real even $2\pi$-periodic function whose zeros are finitely many distinct simple pairs $\pm k_\alpha$, with $0<k_\alpha<\pi$. Write $v_\alpha=|D'(k_\alpha)|$, $z_\alpha=e^{\ii k_\alpha}$, and fix $\kappa>0$. For $\mu>0$ take the infinite-space, continuous-imaginary-time centered Gaussian with Fourier covariance
\[
  G_\mu(k,\omega)=\frac{1}{\kappa(\omega^2+D(k)^2+\mu^2)}.
\]
Only the phases $e^{2\pi\ii\chi_j(t)}$ need a limit as $\mu\downarrow0$. Set $E_\mu=(D^2+\mu^2)^{1/2}$. Gaussian integration gives the characteristic function of any finite list of integer charges $s_i$ at $(j_i,t_i)$ as the exponential of minus
\[
 \frac{\pi^2}{\kappa}\int_{-\pi}^\pi\dk\,
 \frac{1}{E_\mu(k)}
 \sum_{i,l}s_i s_l e^{\ii k(j_i-j_l)}e^{-E_\mu(k)|t_i-t_l|}.
\]
The time-dependent factor differs from $1$ by $O(E_\mu)$ for fixed insertion data. The remaining numerator is $|\sum_i s_i e^{\ii kj_i}|^2$. Its nonzero value at any node produces a positive logarithmic divergence, hence zero expectation. If every node charge vanishes, its numerator has a double zero at each node and the integral has a finite limit by domination. This proves existence of every Fourier moment of the joint phases and the exact selection rule
\begin{equation}
 \sum_i s_i z_\alpha^{j_i}=0\quad\text{for every }\alpha.
 \label{eq:neutral}
\end{equation}
Compactness of the phase torus and uniqueness from Fourier moments give consistent probability laws on finite sets. Write $\avg{\cdot}$ for these limiting expectations. A massless real field with finite point variance is not required.

For a finite spatial pattern of integer charges $m_j$ write $M(\xi)=\sum_j m_j\xi^j$, where $\xi$ denotes a formal lattice shift. Its copy at time zero and opposite copy at time $T$ obey \eqref{eq:neutral}, whether or not $M(z_\alpha)=0$. Their expectation is $e^{-S_M(T)}$, where
\begin{align}
 S_M(T)&=\frac{2\pi^2}{\kappa}\int_{-\pi}^{\pi}
 \frac{|M(e^{\ii k})|^2(1-e^{-|D(k)|\,|T|})}{|D(k)|}\dk,\nonumber\\
 S_M(T)&=A_M\log |T|+b_M+o(1),&
 A_M&=\frac{4\pi}{\kappa}\sum_\alpha
       \frac{|M(z_\alpha)|^2}{v_\alpha}.
 \label{eq:multi}
\end{align}
Indeed, on each side of each node use the coordinate $x=|D(k)|$. The smooth weight at $x=0$ is $|M(z_\alpha)|^2/v_\alpha$, with an $O(x)$ error. The error after division by $x$ is integrable; its integral has a finite limit. The constant part multiplies $\int_0^\delta(1-e^{-x|T|})\dd x/x=\log|T|+c_\delta+o(1)$. Both sides of both nodes in each pair contribute. Each $b_M$ is finite for a \emph{fixed} pattern, not uniformly in its width or multiplicity.

Write $A=A_1$ for the exponent for $M(\xi)=1$ and $A_r=A_{1-\xi^r}$ for a spatial difference, $r\ge1$. Sample the continuous Gaussian phase state at integer times and let
\[
 V_{j,t}=\cos(2\pi\chi_j(t)),\qquad F_{L,B}=\sum_{j=1}^L\sum_{t=1}^B V_{j,t},
 \qquad p_{L,B}(y)=\frac{\log\avg{e^{yF_{L,B}}}}{LB}.
\]
Boundedness of $F_{L,B}$ makes $p_{L,B}$ analytic near zero. Its fourth derivative at zero is the fourth cumulant of $F_{L,B}$ divided by $LB$. The Taylor coefficient is this derivative divided by $4!$.

\begin{theorem}\label{thm:main}
Suppose $A>3$ and at least one $k_\alpha/(2\pi)$ is irrational. For every integer $B\ge1$ the limit
\[
 \mathcal X_4(B)=\lim_{L\to\infty}p_{L,B}^{(4)}(0)
\]
exists. There is a constant $C<\infty$ depending only on the reference state such that for each fixed $r$ with $0<A_r<1$ there are $c_r>0$ and $B_r<\infty$ for which
\[
 \mathcal X_4(B)\ \ge\ c_r B^{1-A_r}-C,\qquad B\ge B_r.
\]
For each $0<\epsilon<1$ a fixed $r$ can be chosen with $0<A_r<\epsilon$. In particular, $\mathcal X_4(B)\to+\infty$. This is a family of lower bounds, not an asymptotic linear growth law. No positive lower bound uniform in $r$ is claimed for $c_r$, and $A>3$ is sufficient, not asserted necessary.
\end{theorem}
With the convention $2\Delta=A$ for the elementary temporal pair, the range $\Delta>2$ lies inside the theorem. The order is bulk at positive mass, zero mass on finite phase lists, $L\to\infty$ at fixed $B$, and finally $B\to\infty$. The windows restrict the source rather than imposing a new boundary condition on the Gaussian field.

\section{The connected fourth derivative}\label{sec:proof}
\subsection{Classification and the two-site identity}
Fix one irrational node $z$. Four signed unit charges $s_i z^{j_i}$ satisfying \eqref{eq:neutral}, $s_i=\pm1$, split into two antipodal pairs. Indeed, if two of the four sum to $w\ne0$, the unordered pair of points on the unit circle with sum $w$ is unique: they are symmetric about the line through $w$, with their midpoint fixed at $w/2$. The negatives of the other two have the same sum. If $w=0$, each pair is already antipodal. Distinct site powers of $z$ cannot coincide even up to sign, since that would make $z$ a root of unity. Each pair therefore consists of opposite signs \emph{at the same site}. Such a pair automatically cancels at every other node. The corresponding two-charge rule gives $\avg{V_{j,a}V_{k,b}}=0$ for $j\ne k$, while a single cosine has zero mean. Thus neither a fourth moment nor a disconnected pairing contributes on three or four sites, or for occupancy $3+1$.

This classification is specific to fourth order: the rotor below has the five-unit relation ${2-z+2z^2=0}$. Set $S=S_1$, $f(t)=e^{-S(t)}$. For $j\ne k$, define the real increments $X=2\pi(\chi_j(a)-\chi_j(b))$, $Y=2\pi(\chi_k(c)-\chi_k(d))$ using their finite massless covariances. Let $K=\avg{XY}$. Exactly four sign choices in the product of four cosines survive. They contribute $\frac14 f(a-b)f(c-d)\cosh K$. Only the within-site disconnected pairing survives, of size $\frac14 f(a-b)f(c-d)$. Write
\[
 C_{j_1 j_2 j_3 j_4}(t_1,t_2,t_3,t_4)
 :=\cum(V_{j_1,t_1},V_{j_2,t_2},V_{j_3,t_3},V_{j_4,t_4})
\]
for the fourth joint cumulant. Subtraction gives
\begin{equation}
 C_{jjkk}(a,b,c,d)=\tfrac14 f(a-b)f(c-d)(\cosh K-1)\ge0.
 \label{eq:pos}
\end{equation}
No sign of $K$ is assumed. For $r=k-j$ its integral is
\begin{align}
 K&=\frac{2\pi^2}{\kappa}\int_{-\pi}^{\pi}
   \frac{\cos(qr)}{|D(q)|}
   \bigl(h_{ac}-h_{ad}-h_{bc}+h_{bd}\bigr)\frac{\dd q}{2\pi},
 &h_{uv}&=e^{-|D(q)|\,|u-v|}. \label{eq:K}
\end{align}
For fixed bounded times the parenthesis has no constant term at $|D|=0$. After division by $|D|$ it is smooth as a function of $|D|$ up to zero. As a function of $q$ it is continuous, piecewise smooth and has finite jumps in its first derivative. Integration by parts twice on the component arcs, retaining those jumps, gives $K=O_B(r^{-2})$ and \eqref{eq:pos} gives $C_{jjkk}=O_B(r^{-4})$.

\subsection{A negative contribution that stays bounded}
The one-site fourth cumulant equals $-3/8$ at four coincident times. Discarding it on the basis of the two-site sign would invalidate the lower bound. We need the following cancellation.
\begin{lemma}
If $A>3$, then $\sum_{t_2,t_3,t_4\in\Z}|C_{0000}(0,t_2,t_3,t_4)|$ is finite.
\end{lemma}
\begin{proof}
Put the times in increasing order and translate their minimum to zero. Denote the gaps by $u,v,w\ge0$. Let
\[
 P_0=f(u)f(w),\quad P_1=f(u+v)f(v+w),\quad P_2=f(u+v+w)f(v).
\]
For any neutral sign assignment on one site the expectation is
$\exp(\sum_{i<j}s_i s_j S(|t_i-t_j|))$. Pair the six assignments into three pairs under simultaneous sign reversal, then subtract the three disconnected pairings. The result is
\begin{equation}
 8 C_{0000}=\frac{P_1P_2}{P_0}+\frac{P_0P_1}{P_2}+\frac{P_0P_2}{P_1}
 -2(P_0+P_1+P_2).
 \label{eq:one}
\end{equation}
Writing $\langle t\rangle=1+t$ for $t\ge0$, we have $f(t)\asymp\langle t\rangle^{-A}$ by \eqref{eq:multi}. Moreover $|S''(t)|\lesssim\langle t\rangle^{-2}$ on the positive half-line, using the one-sided derivative at zero. Differentiation of the integrand gives an integral bounded by a constant times $\int |D|e^{-|D|t}\dd k$, with an $O(t^{-2})$ node contribution. Constants below are uniform in the gaps.

If $u$ is largest, $f(u),f(u+v),f(u+v+w)$ are all comparable to $\langle u\rangle^{-A}$. Removing this common factor from each $P_i$ leaves factors comparable respectively to $f(w),f(v+w),f(v)$. Each of these and any product of two divided by the third is bounded. For the only possibly larger ratio use $\langle v+w\rangle\le\langle v\rangle\langle w\rangle$. Thus $|C_{0000}|\lesssim\langle u\rangle^{-A}$, summable after counting the $O(\langle u\rangle^2)$ choices of smaller gaps. Reflection treats a largest $w$.

If $v$ is largest, put $Q=P_1/P_2$. A mixed finite difference of $S$ gives
\[
 |\log Q|=\left|\int_0^u\int_0^w S''(v+s+t)\dd t\dd s\right|
 \lesssim uw\,\langle v\rangle^{-2}.
\]
This is uniformly bounded. Hence $Q+Q^{-1}-2\lesssim u^2w^2\langle v\rangle^{-4}$. The three terms of \eqref{eq:one} that combine as $P_0(Q+Q^{-1}-2)$ have absolutely summable total after summing them together: use $\sum u^2 f(u)<\infty$ twice and then sum $\langle v\rangle^{-4}$. Also $P_1,P_2\lesssim\langle v\rangle^{-2A}$. Finally,
\[
 \sum_{u,w\le v}\frac{P_1P_2}{P_0}\lesssim
 \langle v\rangle^{-4A}\left(\sum_{u\le v}\langle u\rangle^A\right)^2
 \lesssim\langle v\rangle^{2-2A}.
\]
The latter bound also controls the sums of $P_1,P_2$. Summing in $v$ finishes this region. There are at most $4!$ orderings and fixing one time specifies the translation. This proves the lemma.
\end{proof}

\subsection{From a rectangle to the entire derivative}
At fixed $B$ the spatial sum of connected terms converges: the one-site term is finite and the two-site tail is absolutely summable by \eqref{eq:K}. For every $r\ge0$ let $H_r(B)$ be the sum of $C_{00rr}(a,b,c,d)$ over $1\le a,b,c,d\le B$, divided by $B$. Counting spatial origins gives
\[
 p_{L,B}^{(4)}(0)=H_0(B)+6\sum_{r=1}^{L-1}(1-r/L)H_r(B).
\]
There are $L-r$ choices for the left site and six ways of assigning its two slots. The $O_B(r^{-4})$ bound allows dominated convergence in this identity only at fixed $B$. The lemma bounds the entire normalized one-site part below by $-C$ independently of $B$, by fixing one time and summing all its relative times.

For two sites a distance $r$ apart, take the same two times $s,s+T$ on each. Write $S_\pm=S_{1\pm\xi^r}(T)$. The four neutral sign assignments give
\[
 C_{00rr}(s,s+T,s,s+T)=\tfrac18(e^{-S_-}+e^{-S_+})-\tfrac14e^{-2S(T)}.
\]
The identity $S_-+S_+=4S(T)$ follows by adding the squared charges in the integral. If $A_r<1$ and $A>3$, then $A_r<2A$ and the log slopes of the three displayed terms are $A_r$, $4A-A_r$ and $2A$, respectively. Hence the rectangle is asymptotic to $e^{-b_{1-\xi^r}}T^{-A_r}/8$. For each $T\le B/2$ there are $B-T\ge B/2$ origins $s$. Retaining just this one ordering of these rectangles and using nonnegativity for every other two-site contribution gives
\[
 \mathcal X_4(B)\ge c'_r \sum_{T_0\le T\le B/2} T^{-A_r}-C .
\]
This proves the power-law bound. For recurrence, partition the torus of all node angles into $N$ equal intervals in each of its $d$ coordinates. Among $N^d+1$ consecutive powers of $(z_\alpha)_\alpha$ two lie in the same box, yielding $1\le r\le N^d$ with $|1-z_\alpha^r|\le 2\pi/N$ for all $\alpha$. The irrational coordinate prevents exact equality to the identity. Taking $N$ sufficiently large proves the last assertion of Theorem~\ref{thm:main}. The order is to fix this finite $r$ first, then send $B$ to infinity.

Figure~\ref{fig:rectangle} illustrates why the power and the size of the response should not be conflated.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/neutral-rectangle.pdf}
\caption{A rectangle retained in the lower bound. (A) Space runs horizontally and time vertically. The two charges cancel at each site across time even when a horizontal dipole is not neutral. (B) Computed natural logarithm of the full connected rectangle at fixed $r=19$ and $\kappa=0.2$ in the rotor reference. The line joins four quadrature values; it is not a fit or a plot of the full susceptibility.}\label{fig:rectangle}
\end{figure}

There is also a continuous-time version, with $\sum_{t=1}^B$ replaced by $\int_0^B\dd t$. One cannot retain exact rectangles alone, since their four-time volume is zero. Use times $(s,s+T)$ at the first site and $(s+u,s+T+v)$ at the second, where $0\le u,v\le1$, $T_0\le T\le B/2$ and $0\le s\le B-T-1$. This change of variables has unit absolute Jacobian. In the exponent of each of the two neutral channels and in the disconnected product, the offset changes each time difference by at most two. For $x=|D(k)|$ the difference between the corresponding decaying exponentials is bounded by $2x$ by the mean value theorem. Division by $x$ in the action therefore leaves a bounded change uniform in $s,T,u,v$. The slow positive channel is bounded below by a constant times $T^{-A_r}$; the subtracted product is $O(T^{-2A})$. The other channel is nonnegative. Integrating this box and dividing by $B$ thus gives the same power lower bound. The gap estimates in the one-site lemma are integrable with sums replaced by integrals, and the fixed-window spatial bound is unchanged. Continuous-time integrals may equivalently be defined by their finite-window Riemann sums: the phase increment $2\pi(\chi_j(t)-\chi_j(t'))$ has variance $2S(|t-t'|)=O(|t-t'|)$ near zero. The two-point selection rule then gives $\avg{(V_{j,t}-V_{j,t'})^2}=1-e^{-S(|t-t'|)}=O(|t-t'|)$, so the cosine process is mean-square continuous.

If all the analytic germs $p_{L,B}$ extended to a common disk about zero with a common bound, Cauchy's estimate would bound all their fourth derivatives there. The theorem rules this out. It makes no claim that a separately defined limiting pressure is not four times differentiable: passing a derivative through the sequence of limits would require a new estimate.

\section{The modulated rotor and a Gaussian shell}\label{sec:rotor}
The elementary example arises from the zero-offset open rotor on $L\ge3$ sites with $U,J>0$ and integer occupations. With incomplete interactions omitted, its Hamiltonian is
\[
 H=\frac U2\sum_{j=0}^{L-1}n_j^2
 -J\sum_{j=1}^{L-2}\cos(2\theta_{j-1}-\theta_j+2\theta_{j+1}).
\]
Writing $P(\xi)=2-\xi+2\xi^2$ and $z=e^{\ii k_*}$, $\cos k_*=\frac14$, gives $P(z)=0$ and $z+z^{-1}=\frac12$. In particular $z$ cannot be a root of unity: a rational algebraic integer must be an integer. Real and imaginary parts of $\sum_j z^j n_j$ are conserved by each term. In the sector in which both vanish, $N(\xi)=\sum_{j=0}^{L-1}n_j\xi^j$ vanishes at $z$. The primitive quadratic $P$ is irreducible over $\mathbb Q$ (discriminant $-15$). Gauss's lemma shows $N=PX$ for a unique $X\in\Z[\xi]$ of degree at most $L-3$, allowing the zero polynomial. Conversely every such $X$ is allowed. In the occupation basis the two exponentials in each cosine shift $N$ by $\pm \xi^{j-1}P$, so the $L-2$ internal integer heights are connected by unit shifts $T_a$. The exact sector Hamiltonian is
\[
 H_X=\tfrac U2\|PX\|_2^2-\tfrac J2\sum_a(T_a+T_a^\dagger),
\]
where the norm is the Euclidean norm of the coefficients. This is the zero-sector construction of \cite{sala}. Connectivity uses the unbounded integer site spectrum and does not automatically carry over to bosonic truncations.

Quadratic expansion of the hopping dispersion and a time rescaling give the reference action $\frac\kappa2\int\sum_j[(\partial_\tau\chi_j)^2+(2\chi_{j-1}-\chi_j+2\chi_{j+1})^2]\dd\tau$. Its spatial symbol is $D(k)=4\cos k-1$ with $v_*=\sqrt{15}$. The normalization in \eqref{eq:multi} is fixed by this action, not by matching a critical point. In a pinned positive-definite Villain height model, finite-dimensional Poisson summation reads
\[
 \sum_{X\in\Z^d}e^{-\kappa X^\top H_0 X/2}
 =\frac{(2\pi/\kappa)^{d/2}}{\sqrt{\det H_0}}
  \sum_{m\in\Z^d}e^{-(2\pi^2/\kappa)m^\top H_0^{-1}m}.
\]
It explains the integer defect patterns in that model. It does not identify the true temporal hopping weights of the rotor with Villain weights.

It is useful to ask if an elementary perturbation can at least produce a spatial difference at the first nonzero Gaussian-shell order. Let $a=2\pi$ and separate the field into a slow part and a fast Gaussian part with variance $C_0$ and relative covariance $C_f(r,t)$. Subtracting the product of the fast expectations from the fast expectation of two cosines gives a difference channel with multiplier
\[
 \tfrac12 e^{-a^2 C_0}\big(e^{a^2 C_f(r,t)}-1\big)
\]
on the cosine of the difference of the slow fields; the sum channel has $C_f$ replaced by $-C_f$. Choose a smooth shell multiplying the bulk covariance by
$e^{-(\omega^2+D^2)/\Lambda_h^2}-e^{-(\omega^2+D^2)/\Lambda_l^2}$
with $\Lambda_l=\Lambda_h e^{-\delta\ell}$. The leading time-integrated difference multiplier in the thin-shell expansion is $(a^2/2) I_r$, with
\[
 I_r=\frac1\kappa\int_{-\pi}^{\pi}\cos(kr)
 \frac{e^{-D^2/\Lambda_h^2}-e^{-D^2/\Lambda_l^2}}{D^2}\dk .
\]
For fixed $r$ with $\cos(rk_*)\ne0$ and fixed ratio of cutoffs, the low-energy asymptote is
\[
 I_r\sim \frac{2\cos(rk_*)}{\kappa\sqrt{\pi}v_*}
       (\Lambda_l^{-1}-\Lambda_h^{-1}).
\]
To see the constant, sum both sides of both simple nodes in the coordinate $x=|D|$ and use $\int_0^\infty(e^{-x^2/h^2}-e^{-x^2/l^2})\dd x/x^2=\sqrt\pi(l^{-1}-h^{-1})$. At good recurrences this is positive. This is a source in a specified Gaussian shell and a leading local, low-external-frequency expansion. It neither fixes the sum of all microscopic contributions to a composite coupling nor controls the subsequent flow.

\section{Arithmetic of complete node charges}\label{sec:arith}
\subsection{A dyadic route to small dimensions}
A recurrence dipole has two unit insertions at a growing separation $r$. The same small-charge effect can be achieved by a different family whose width is modest but whose integer multiplicities grow. Since $1+z^2=z/2$, set
\[
 M_n(\xi)=(1+\xi^2)^n,\qquad M_n(z)=2^{-n}z^n,\qquad
 A_{M_n}=4^{-n}A .
\]
The support width is $2n$ and the coefficient $\ell^1$ norm is $2^n$. None is spatially neutral. Each acquires an exactly neutral spacetime partner by taking the opposite pattern at a later time. The full single-node charge ring is
\[
 \Z[z,z^{-1}]=\Z[1/2]+z\Z[1/2].
\]
Indeed $1/2=z+z^{-1}$ belongs to the left side, while $z^{-1}=1/2-z$ and $z^2=z/2-1$ prove the right side is a ring containing both generators. The vectors $1,z$ are linearly independent over $\R$ in the complex plane, so dyadic coefficients give a dense real-plane subset. In particular a displacement of the two real soft-mode amplitudes pairing integrally with every residual charge must pair to zero with both $1$ and $z$ by testing their arbitrarily small dyadic multiples. Thus no nonzero shift of the soft-mode envelope is a period for all residual charges. This is not a proof of a particular compact phase.

The identity $M_{n+1}=M_n+\xi^2M_n$ also gives a finite sequence of leading Gaussian-shell \emph{sum} sources. Namely, filter the fast Gaussian field by the coefficients of $M_n$, multiplying its spectral covariance by $|M_n(e^{\ii k})|^2$. In the preceding integral the leading factor at $r=2$ is now $4^{-n}\cos(2k_*)=-(7/8)4^{-n}$. This computes the coefficient linear in shell thickness, not the full effective coupling. The sum channel has the opposite sign in its connected multiplier, so for each fixed $n$ this coefficient is positive at sufficiently low energy. No choice uniform in $n$ is needed or asserted. Generating the explicit unreduced $M_n$ from elementary unit charges costs at least $2^n$ insertions. Equivalent representatives need not have this cost.

\subsection{When the evaluation module is discrete}
Let $P$ now be any nonzero finite-range integer Laurent polynomial. Take \emph{every} distinct unit-circle root as a node, using one coordinate per conjugate pair and one real coordinate for each real root. Assume the soft roots simple when interpreting the resulting norm as a Gaussian logarithmic dimension. Let $\Gamma(M)=(M(z_\alpha))_\alpha$, where $M\in\Z[\xi,\xi^{-1}]$, and identify patterns differing by a pattern of zero evaluation.
\begin{proposition}\label{prop:lattice}
The image of $\Gamma$ in the product of the real and complex coordinates is discrete if and only if every unit-circle root is a root of unity.
\end{proposition}
\begin{proof}
If one component is not a root of unity, the simultaneous recurrence argument of Section~\ref{sec:proof} supplies nonzero images of $1-\xi^r$ tending to zero in all coordinates. This also holds in any positive-definite norm. If all nodes are roots of unity, their minimal cyclotomic polynomials divide the integer polynomial obtained by clearing Laurent powers in $P$. Consequently all conjugates occur. The product $C$ of the distinct such cyclotomic factors is monic and has constant term $\pm1$. Modulo $C$, $\xi^{-1}$ is an integer polynomial in $\xi$, so each Laurent polynomial has an integer representative of degree $<d=\deg C$. Evaluation on the chosen coordinates is an injective real-linear map on real polynomials of degree $<d$: a vanishing real polynomial must vanish at both roots of each nonreal pair and at each real root. Real dimensions agree. Thus evaluation is an isomorphism of finite-dimensional real spaces and the image of $\Z^d$ is a lattice. The empty-node case is the trivial image.
\end{proof}
For $P=\Phi_5$, both $\zeta=e^{2\pi\ii/5}$ and $\zeta^2$ are needed. For $M$ nonzero modulo $\Phi_5$, the field norm $|M(\zeta)|^2|M(\zeta^2)|^2$ is a positive integer (also for Laurent $M$, since $\zeta$ is a unit). Therefore $|M(\zeta)|^2+|M(\zeta^2)|^2\ge2$, with equality for $M=1$. The projections of $(1+\xi^2)^n$ have magnitudes $\varphi^{-n}$ and $\varphi^n$, respectively, where $\varphi=(1+\sqrt5)/2$. Retaining just the first falsely predicts a vanishing charge. For $\Phi_6=\xi^2-\xi+1$, $1-\xi^6$ instead has exactly zero evaluation. Such a pattern has no charged logarithm in \eqref{eq:multi}; it is not an arbitrarily weak nonzero vertex.

Figure~\ref{fig:projections} contrasts the contraction at the irrational node with the result of keeping both cyclotomic node pairs.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/charge-projections.pdf}
\caption{Magnitude, not squared norm, of the same pattern $M_n(\xi)=(1+\xi^2)^n$. Points are exact expressions at integer $n$; lines guide the eye. (A) For the rotor node the entire charge contracts. (B) For $\Phi_5$ the component at $\zeta$ shrinks but the one at $\zeta^2$ grows. Dropping the latter would reverse the conclusion about small nonzero charges.}\label{fig:projections}
\end{figure}

The algebraic completion also has a simple conservation-law meaning. A finite transition of integer occupations is an integer polynomial $M$. If conservation requires $M(\lambda)=0$ for an algebraic $\lambda\ne0$, the primitive minimal polynomial divides $M$ and every conjugate is conserved as well. For example $P=\xi^4-\xi^3-\xi^2-\xi+1$ reduces under $x=\xi+\xi^{-1}$ to $x^2-x-3$. Its two $x$ roots are one in $(-2,2)$ and one greater than $2$. The polynomial is irreducible: over $\mathbb Q(\sqrt{13})$, the discriminant of $\xi^2-xt+1$ is $x^2-4=x-1$, whose norm is $-3$ and hence is not the norm of a square. There is a real reciprocal pair and a unit pair which cannot be cyclotomic because of the real conjugate outside the circle. An integer local vertex avoiding logarithmic fluctuations at the unit pair vanishes at the exponential pair as well. This is an algebraic and Gaussian restriction on candidate local order parameters, not evidence for a disorder-free glass.

\section{Core costs in the rotor reference}\label{sec:cost}
The logarithmic slope does not control the additive finite part $b_M$ or the order at which a representative first enters perturbation theory. Differences by multiples of $P=2-\xi+2\xi^2$ leave the charge unchanged. Table~\ref{tab:core} compares exact representatives and finite-time estimates at $\kappa=0.2$. For example $(1+\xi^2)^2-(-1+\xi+\xi^4)=P(\xi)$. The cubic-power rows show that reducing the unit count from five to four can \emph{increase} the estimated core. The very small four-power charge of $1-\xi^4+\xi^8$ follows also from $2\cos(4k_*)-1=1/16$.
\begin{table}[ht]
\centering
\caption{Equal charges within each horizontal group, different costs ($\kappa=0.2$). Width is the largest occupied site minus the smallest. The last column is $S_M(10^6)-A_M\log(10^6)$, not a measured fugacity.}\label{tab:core}
\begin{tabular}{@{}lrrrr@{}}\toprule
Pattern $M$ & Width & $\|m\|_1$ & $|M(z)|^2$ & Core estimate\\\midrule
$(1+\xi^2)^2$ & 4 & 4 & $1/16$ &183.81\\
$-1+\xi+\xi^4$ &4&3&$1/16$&108.43\\\addlinespace
$(1+\xi^2)^3$&6&8&$1/64$&582.03\\
$1+\xi^2-\xi^3-\xi^5-\xi^6$&6&5&$1/64$&191.06\\
$1-\xi^2+2\xi^7$&7&4&$1/64$&322.90\\\addlinespace
$(1+\xi^2)^4$&8&16&$1/256$&1983.77\\
$1-\xi^4+\xi^8$&8&3&$1/256$&139.19\\\bottomrule
\end{tabular}
\end{table}

For the finite representative calculation fix target $M_n(z)$, width bound $R$, and $|m_j|\le20$ for $0\le j\le R$. Minimize $\sum_j a_j$ with integer variables $m_j$, $a_j\ge|m_j|$ and the two rational linear equalities specifying $M(z)$. The two coordinates of successive powers of $z$ obey $(a,b)\mapsto(-b,a+b/2)$ in the basis $(1,z)$. Thus the constraints and feasibility of each returned pattern can be checked exactly after a floating mixed-integer solve. For $n=2,3,4,5,6$ respectively, the solver returned the following costs at $R=2n,\,2n+2,\,2n+4$: $(3,3,3)$, $(5,4,4)$, $(3,3,3)$, $(6,6,6)$ and $(5,5,5)$. Exact evaluation certifies feasibility of the witnesses, not the solver's numerical lower bounds. Equal costs can correspond to different representatives and cores. The search over $n=2,\ldots,6$ and $R=2n,2n+2,2n+4$ does not establish a global optimum without degree and coefficient bounds. The height-reduction theorem of Akiyama, Thuswaldner and Za\"imi \cite{digits} provides bounded-digit representations under its algebraic hypotheses, not a degree bound or a core-action bound for this physical cost.

For numerical checks, the frequency integral is analytic. Adaptive one-dimensional quadrature for \eqref{eq:multi} is split at the nodes and on a geometric scale down to order $1/(v_* T)$. At $\kappa=0.2$, the measured slopes between $T=10^5$ and $10^6$ for the elementary pattern and $1-\xi^r$ at $r=5,19,62$ are respectively $16.22311470$, $1.52091700$, $0.12708347$, and $0.02832471$. The predicted slopes are $16.22311470$, $1.52091700$, $0.12708346$, and $0.02832453$. For $n=0,\ldots,5$ the slopes of $M_n$ track $16.22311470/4^n$. At $r=19$, the connected rectangle at $T=100$ has $\log C\simeq-138.17$. A small exponent can coexist with negligible finite-time signal. At upper cutoff $0.01$ and logarithmic shell width $0.02$, the leading sum-source kernels $-2\pi^2 I^{(n)}_2$ for $n=0,1,2,3$ are approximately $50.83$, $12.71$, $3.18$, and $0.79$; $I^{(n)}_2$ denotes the filtered cross covariance. None of these numbers is an interacting coupling.

A further finite control enumerated $29{,}120$ sign choices indexed by nondecreasing quadruples of sites in $0,\ldots,12$ and four independent signs. Exactly $390$ assignments were neutral and every one paired sitewise. Twelve arbitrary-time two-site evaluations were positive. Direct summation on one site agreed with \eqref{eq:one} in four tests, including widely separated neutral pairs; the coincident value is negative. At $r=19$, offsets $(0.1,-0.2)$ on the second site gave a rectangle slope between $T=10^4$ and $10^5$ of $0.12708588$ against $A_{19}=0.12708346$. These are consistency checks for the proof, not finite-volume estimates for a quantum ground state.

\section{What the obstruction leaves open}
The fourth-order bound depends on exact charge selection in the massless reference. A finite-volume construction before mass removal, or a positive-mass calculation, need not obey the same exact projected selection rule. A transfer to the physical pressure would require a uniform estimate on precisely those terms, with the true compact transfer weights. A nonzero leading shell source does not show that the microscopic coupling trajectory misses a curved critical manifold. The numerically observed liquid behavior in related bosonic chains \cite{sala} is not refuted by a bound on this Gaussian derivative. Even departure from the reference would not identify a massive rather than a different gapless phase. Berry phases, symmetries forbidding the elementary cosine, multiple field components, repeated soft zeros and extended soft manifolds fall outside the theorem. The result isolates a concrete diagnostic for the specified reference without resolving any of those phase questions.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations and literature analysis. Astra 6.2 assisted with manuscript preparation and revision; Gemini Neon High provided an independent manuscript critique. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}